\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,needspace}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}
\usepackage{aimr-frontmatter}
\newcommand{\PaperAssuranceStatus}[1]{%
  \par\noindent\textbf{Assurance status.} #1\par\medskip}
\ifdefined\pdfgentounicode\input{glyphtounicode}\pdfgentounicode=1\fi
\newtheorem{theorem}{Theorem}
\numberwithin{equation}{section}
\newcommand{\papertitle}{Longer split edges in contact-shift decagons}
\newcommand{\editiondate}{13 November 2026}
\hypersetup{pdftitle={\papertitle},pdfauthor={Robert Barritz}}
\PaperTitle{\papertitle}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{1}
\PaperEditionDate{\editiondate}
\begin{document}
\PaperTitleBlock
\begin{abstract}
We vary the split amplitude in a family of origin-symmetric decagons near an
affine-regular hexagon. In the interior of the amplitude interval, the
Banach--Mazur distance excess is exactly the construction parameter and the
optimal linear map is unique up to hexagon symmetry. At the endpoint, a
second-order strip deficit contributes half its positive part to the distance
excess at second order. Under stated predecessor premises, a competing
enclosure orientation has a centered minimizer and takes over earlier as
the split length grows. This gives a decreasing cubic ceiling for the
centering gap. The original shortest split retains the largest intrinsic
cubic coefficient in the family.
\end{abstract}
\PaperAssuranceStatus{These results are provisional. A separate AI review
reconstructed the metric and enclosure arguments and found a missing endpoint
side check, which is included here. A subsequent AI manuscript review
helped make the localization and comparison steps explicit. The index
comparison depends on stated
earlier results. Exact finite checks cover algebra and selected enclosures.
Establishing the claims still requires verification of the continuous
arguments and their dependencies. Qualified human mathematical examination
and formal proof verification are undocumented.}

\section{The family and its cubic gap}

For an origin-symmetric planar convex body \(K\) with interior, its gauge is
\(N_K(x)=\inf\{t>0:x\in tK\}\). The vertex index \(V(K)\) is the infimum
of the sum of the gauges of the actual extreme vertices over all enclosing
convex polygons \cite{bl}. The centered index \(W(K)\) restricts the same
infimum to origin-symmetric quadrilaterals with four extreme vertices.
Set \(e_1=(1,0)\), \(e_2=(0,1)\), and
\(H=\operatorname{conv}\{\pm e_1,\pm e_2,\pm(1,1)\}\). We use the
untranslated linear convention
\[
\delta(K)=\inf\{\rho-1:H\subset LK\subset\rho H,\ L\in\mathrm{GL}_2(\mathbb R),\ \rho\ge1\}.
\]

The orientation-switch paper \cite{tie} gives the intrinsic cubic
coefficient \((36+35\sqrt2)/48\) at split amplitude one. We keep its other
contact data and lengthen the split along the same ray. The diagonal
enclosure costs stay fixed at each choice of the other parameters. The
competing orientation has a centered minimizer and its first-order tie moves
downward. At the largest split, reoptimizing the sandwich map can increase
the true distance at second order, which further lowers the intrinsic gap.

\paragraph{Construction.}
Write \(r=\sqrt2\), \(T=1+r\), \(G=2+r\), \(\tau=r-1\),
\(s_0=2-r\), \(B=T/2\), \(m_0=G+r/2\),
\(a_c=(9+8r)/4\), and \(b_*=33/4-5r\). For \(1\le g\le r\), set
\begin{gather*}
 P_h=1+h,\qquad \Gamma=G-ah,\qquad \sigma=s_0+(b+s_0-\beta\tau)h,\\
 U_y=1+\beta h-\beta h^2/\sigma,\qquad
 d=\frac{\Gamma hU_y}{1+\Gamma\beta h},\qquad
 M=\begin{pmatrix}P_h&\beta h\\d&U_y\end{pmatrix},\\
 v=M^{-1}\binom{1-h^2/(1-d)}{P_h}=(A,D),\qquad
 z=M^{-1}\binom{-\sigma}{P_h-\sigma}=(-s,z_y),\\
 w_g=(-1+gh,\Gamma gh),\qquad
 K_g=\operatorname{conv}\{\pm e_1,\pm v,\pm e_2,\pm z,\pm w_g\}.
\end{gather*}
The parameters \((a,b)\) lie in a bounded closed box and \(\beta\) lies
in a compact subinterval of \((0,1)\). The notation \(h\) denotes the
construction parameter throughout.

\paragraph{Index premises.}
H1 is \(V(H)=W(H)=3+2\sqrt2\) and the cost lower bound of six for
every genuine enclosing pentagon \cite[Theorem~1.1 and \S5]{hex}.
H2 is the complete equality classification of the enclosing
quadrilaterals, including the endpoints of all three limiting orientation
segments \cite[Lemma~3.1]{oct}. We use the localized actual-enclosure
comparisons of \cite[\S\S3.1, 4.1--4.2]{nl} and
\cite[\S2.1]{cs}, as specified below. These premises come from the
author's provisional AI-assisted preprints, for which refereeing is
undocumented.

\begin{theorem}[Distance and cubic gap]\label{thm:main}
For small positive \(h\), uniformly on the stated parameter sets and
\(1\le g\le r\), \(K_g\) is a genuine decagon.

\begin{enumerate}
\item On compact subintervals of \([1,r)\), the excess is \(\delta=h\)
and the optimal maps are exactly \(\Phi M\), where \(\Phi H=H\).
\item If \((r-g)/h\to\ell<\infty\), \(a\to a_0\) and
\(\beta\to\beta_0\), then
\[
 \delta=h+\tfrac12(G+GT\beta_0-\tau a_0-T\ell)_+h^2+o(h^2),
\]
where \(x_+=\max(x,0)\). If \((r-g)/h\to\infty\), then \(\delta=h\)
eventually.
\item Under the index premises, the competing orientation has exact
equality \(V_1=W_1=C\), and the global gap satisfies
\[
 W(K_g)-V(K_g)\le\tfrac14\delta^2+c(g)\delta^3+O(\delta^4),\qquad
 c(g)=\frac{11r+4}{16}+\frac{(6r+1)r(2-g)}{24},
\]
uniformly on the stated parameter sets. At each fixed \(g<r\), \(c(g)\)
is approached by admissible sequences when the box and interval allow the
threshold paths below. Thus the largest intrinsic coefficient over this
family is \(c(1)=(36+35r)/48\), with attainment subject to the same
parameter condition.
\end{enumerate}
\end{theorem}

The proof first establishes the exact contact rigidity and the competing
orientation comparison. The diagonal calculation then gives the cubic
ceiling in construction scale. The endpoint calculation gives the metric
correction and distinguishes a fixed endpoint from paths approaching it.

\paragraph{What changes with the split amplitude.}
The length \(J=\Gamma gh\) changes the competing orientation's radial
plateau and hence the first-order tie. In the diagonal orientation the
cap determinants acquire a positive factor \(g\) and the coefficient of
the gauge difference varies, while the cap threshold and the zero of the
gauge difference are independent of \(g\). In the metric calculation the
outer strip loses its first-order slack as \(g\) approaches \(r\).

\section{Exact metric for interior amplitudes}

Put \(m=(z_y-1+s)/(sh)\), so \(m\to m_0\) by the construction. In cyclic order the determinants of the first four successive rays have limits \(1,1,s_0,\tau\), and the fifth equals \(g\Gamma h\). The turns at \(v,e_2\) tend to \(1,s_0\). At \(z,w_g,-e_1\), the leading turn coefficients after division by \(h\) are respectively \(s_0(m_0-Tg),gT\tau,g\), where \(m_0=G+r/2\). For example, the first determinant is \(s h[m-g(\Gamma-1)-gmh]\) since \(z=(-s,1-s+smh)\). All leading coefficients are positive even at \(g=r\) because \(m_0-Tr=r/2\). These turns and ray orders imply strict convexity and all ten extreme points, uniformly for \(1\le g\le r\).

Let \(E=Me_1\), \(E_2=Me_2\), \(C_v=Mv\), \(J_z=Mz\), \(E_w=M(-w_g)\), and \(L_*=1+h+\Gamma\beta h\). The defining shear gives \(E+\Gamma E_2=L_*(1,d/h)\), so
\[
E_w=(1+h-gh L_*,d(1-gL_*)).
\]
The exact inner contacts are \(e_1\) on \([E,E_w]\) with weight \(1/(gL_*)\) on \(E_w\), \((1,1)\) on \([E,C_v]\) with weight \((1-d)/(1+h-d)\) on \(C_v\), and \(e_2\) on \([E_2,J_z]\) with weight \(\beta h/(\sigma+\beta h)\) on \(J_z\). Each weight is in \((0,1)\). The three supporting forms normalized at these points are unchanged because the first edge is on the same line. Their limits are \((1,-1/G),(1,0),(-1,1)\).

The exact outer contacts \(E_x=(C_v)_y=(J_z)_y-(J_z)_x=1+h\) are unchanged. At \(E_w\), the \(x\)-strip has slack \(gh L_*\), the \(y\)-strip is strict at zero, and the \(x-y\) strip has slack
\[
(1+h)-(E_{w,x}-E_{w,y})=(G-gT)h+O(h^2)=T(r-g)h+O(h^2).
\]
For small \(h\) the opposite sides of these same strips are harmless. All checks at the other generators remain as in the source. Also \(w_1=(1-1/g)(-e_1)+w_g/g\), so \(K_1\subset K_g\) and the source's inner containment holds throughout the amplitude interval. This proves \(H\subset MK_g\subset(1+h)H\) uniformly away from \(g=r\).

For optimality use the finite contact subtraction from \cite[\S3.1]{tie}, reproduced here because it excludes corrections on any relative scale. Suppose competitors exist along \(h_j\downarrow0\). Relative to \(M\), the competitors and their inverses are bounded by the two containments, and limits are symmetries of \(H\). Compose with one such symmetry along a subsequence to obtain maps \(I+\Delta_j\) with \(\Delta_j\to0\). If \(\Delta_j\ne0\), pass to a unit limit \(X=\lim\Delta_j/\|\Delta_j\|=\left(\begin{smallmatrix}x&y\\q&t\end{smallmatrix}\right)\). Subtract the six exact contacts before dividing by \(\|\Delta_j\|\). The outer rows give \(x\le0,\ q+t\le0,\ s_0(x-q)+\tau(t-y)\le0\). Applying the inner forms to the inversely transformed hexagon vertices gives \(q\le Gx,\ x+y\ge0,\ t-y\ge0\). Both \(x-q\) and \(t-y\) are nonnegative. The third outer row forces both to vanish. Now \(q=x\le Gx\) and \(x\le0\) force \(x=q=0\). Finally \(t=y\) together with \(q+t\le0\) and \(x+y\ge0\) forces \(t=y=0\). This contradicts the unit norm. The maps with \(\Delta_j=0\) have the exact outer contacts and cannot do better. The same six equalities force every map at factor at most \(1+h\) to be of the form \(\Phi M\), even at the terminal amplitude. Each such map requires a factor at least \(1+h\) by the exact outer contacts. Hence \(\delta\ge h\).

\section{The two competing orientations}

Use H1 (the exact hexagon value and the pentagon exclusion) and H2 (the complete hexagon equality family) as stated in \cite[\S1]{tie}. A common inball and the trial enclosure bound the vertices of any minimizing sequence. Every extreme vertex of an enclosure has gauge at least one, so a cost below six uses at most five vertices. If a limiting list loses a vertex, its deletion gives an enclosure of \(H\) of cost at most \(3+2\sqrt2-1\), contrary to H1. An enclosing triangle costs at least six by the barycentric argument of \cite[Lemma~2.2]{nl}. H1 excludes a genuine limiting pentagon. Complete H2 now places every limiting quadrilateral in one of the three equality segments. The radial rays are \(e_2\), \(e_1\), and \((1,1)\), for orientations zero, one, and the diagonal, respectively. The centered diagonal trial at \(Q=S=B\) contains \(K_g\) and has the selected gauges for small \(h\), by the strict central cap and gauge margins. Its first cost coefficient is \(\kappa_d=B(-T+2\beta)\).

For orientation 1, use the proof of \cite[Lemma~4.1, (4.1)--(4.4)]{tie}. Its radial lower functions are unchanged except that \(J=\Gamma gh\) is now the plateau length per unit radial scale, and the support form on \([w_g,z]\) changes. The limiting forms are unchanged. Indeed the short support form is still \((-1,1/\Gamma)\), while the left and right gauge slopes tend to \(1/G,1-1/G\). The selected star anchor inequalities depend only on \(e_2,v\) and the radial vertices. The two positive dual weights, transverse derivative calculation and limiting full-objective slopes \(-1/2,1/G-1/2,1/2\) are unchanged. Since \(QJ,SJ=O(h)\), the same nested neighborhoods and slope integration clip the actual-enclosure lower objective to radial points \(Qw_g,-Sw_g\). This step needs no feasibility of intermediate enclosures.

In the basis \((-w_g,e_2)\) write \(u=A/(1-gh)\), \(v_*=D+\Gamma gh\,u\), \(k=v_*-1\), \(d_R=Z-u+kR\) for \(R=Q,S\). The exact reciprocal excess over the centered choice is
\[
\frac{v_*Z^2}{u}\frac{k^2(Q-S)^2}{d_Qd_S(d_Q+d_S)}\ge0.
\]
Here \(k/h\to gG-T-\beta>0\), uniformly on the prescribed parameter sets, since \(G-T=1\). Centered attainment persists: the anchor equalities are exact, \(\pm e_1\) and \(\pm z\) have strict limiting slack, and the other gauge forms are strictly smaller at the star. All four turns are strict and the radial vertices are on the chosen ray through the boundary point \(w_g\). The centered cost and stationary radius of Lemma 4.1 therefore apply with these \(u,v_*\); in particular \(V_1=W_1=C\).

Here \(u=1+(g-1-\beta)h+O(h^2)\) and \(k=(gG-T-\beta)h+O(h^2)\). For \(c=(v_*+1)/2\), \(P=1-k^2/[u(v_*+1)]\) and \(R=4v_* /(v_*+1)\), the centered cost \(PZ+RZ/(cZ-u)\) has \(P=1+O(h^2)\), \(R=2+k+O(h^2)\), \(c=1+k/2\). Its unique minimum near \(T\) is at \(Z=(u+\sqrt{Ru/P})/c\), by differentiation. Its derivative in \(h\) at \(Z=T\) is \(B[2(g-1-\beta)-(gG-T-\beta)]\), because \(T/(T-1)^2=B\). The same derivative holds at the optimized radius since the limiting stationary derivative in \(Z\) vanishes. Thus
\[
C-V_d=B[r(2-g)-3\beta]h+O(h^2).
\]
The \(O(h^2)\) for \(V_d\) follows from \S4 below, uniformly on the boxes.

Orientation 0 is excluded using the actual-enclosure lower comparison in \cite[\S\S3.1 and 4.1, (18)--(20)]{nl}. Here are the details of the transfer. If a purported minimizing sequence stays in that orientation, extract \(g\to g_\infty,\ \beta\to\beta_\infty\). Removing \(\pm z\) gives the generic old octagon to within \(o(h)\) at its four generators, with parameters \((\alpha,\beta_{\rm old},\gamma,\delta_{\rm old})=(-1-\beta_\infty,-T-\beta_\infty,g_\infty,Gg_\infty)\). Hence dilate the actual enclosing polygon by \(1+o(h)\) to cover that octagon. At its bounded star slots the unique limiting form is the matching coordinate form, differing by \(o(h)\) on transfer. Near the \(e_2\) radial slots, the old long form and the new form on \([z,e_2]\) both have second coordinate exactly one. Their first coordinates differ by \(O(h)\), producing a cost error \(O(h)|p_x|=o(h)\), while the other old relevant coordinate form differs by \(o(h)\). The short split form has a strict limiting gap there. Signs at opposite slots follow by symmetry. For the original corners \(p_i\) and their dilates \(p_i'\), these estimates give
\[
 \sum_i N_{O_h}(p_i')\le \sum_i N_{K_g}(p_i)+o(h),
\]
where \(O_h\) denotes the fixed-jet old octagon. Thus the octagon lower estimate applies to every such actual sequence at loss \(o(h)\), even though the old source's constants are only fixed-direction constants.

The first row of \cite[Proposition~4.1, (15)]{nl} gives
\[
\kappa_0=B[-\alpha+2\beta_{\rm old}
             +2(\delta_{\rm old}-B\gamma)_+].
\]
The frozen parameters give the excess over the diagonal coefficient
\[
\kappa_0-\kappa_d=B[(3+r)g-r-3\beta]\ge 3B(1-\beta)>0.
\]
At the frozen parameters, \(\delta_{\rm old}-B\gamma=g_\infty(G-B)>0\). This contradicts minimality in orientation 0 by the centered diagonal trial. The argument works for both \(V\) and \(W\). It proves a common small-\(h\) exclusion on the boxes by contradiction and compactness, including when \(g\to r\).

\section{Diagonal comparison and cubic coefficient}

The diagonal reduction in \cite[\S2.1]{cs}, using the coordinates of \cite[\S3.2]{split}, explicitly uses a split point \(w_g=(-1+gh,\Gamma gh)\) with limiting \(g\in[1,r]\). For radial vertices \(-Qv,Sv\), the upper star is \[
 p(Q,S)=\frac{(AS((A-D)Q-1),\,DQ(1+(A-D)S))}{AQ+DS-1}.
\]
The reflected star uses \(Q,S\) interchanged. Thus the intersections and base gauge \(n_u=(-1+mh,1)\) on \([z,e_2]\) depend only on \(v,z\) and the fixed anchors. Write \(Z=Q+S\) and \(F_h(Q,S)=Z+n_u(p(Q,S)+p(S,Q))\). In the two cap determinants the factor \(gh\) is positive and comparable to \(h\) uniformly on \([1,r]\), so the cap threshold \(C_h=\Gamma/(\Gamma A-D)\) is independent of \(g\). The competing gauge difference is \(n_u-n_\ell=k_h(z_y,s)\), with \(k_h/h\to(m_0-Tg)/\tau\) uniformly bounded below by \(r/(2\tau)>0\). Its zero is independent of \(g\). Order \(Q\le S\) by central reflection and write \(Q_g(Z)\) for the root of \((z_y,s)\cdot p(Q,Z-Q)=0\) near \(\tau Z\). 

Write the actual radial vertices as
\[
 q=-Qv+d_h\xi(1,-1),\qquad t=Sv+d_h\zeta(1,-1),
 \qquad d_h=\frac{AD}{(A+D)(A+D-1)}.
\]
For the actual upper star \(u\) the two anchor residuals are the components of
\[
\mathbf s=
\begin{pmatrix}q_y&-q_x-1\\1-t_y&t_x\end{pmatrix}u-
\binom{-q_y}{t_x}\ge0 .
\]
Use \((-t,-q)\) and the negative of the opposite star to define
\(\mathbf s'\) by the same formula. Set
\(\mathcal E=|\xi|+|\zeta|+\|\mathbf s\|_1+\|\mathbf s'\|_1\)
as in \cite[\S2.1]{cs}. The positive anchor weights and transverse cancellation bound any actual cost below by the radial lower objective plus \(c_{\rm err}\mathcal E\) for a uniform \(c_{\rm err}>0\). The two anchor
systems are uniformly invertible, so the actual corners differ from the radial
contact corners by \(O(\mathcal E)\). Correct the cap by increasing \(Q\) to
\(\max\{Q,1,Z-C_h\}\) at fixed \(Z\). This moves \(Q\) by \(O(\mathcal E/h)\)
and stays in the outer neighborhood by continuity of the maximum at the
limiting segment. The \(O(h^2)\) product derivative then gives an increase
of at most \(O(h)\mathcal E\) in \(F_h\), absorbed by the positive error
term for small \(h\). The correction weakly decreases the gauge hinge. The active hinge has strictly negative order-\(h\) slope and dominates the order-\(h^2\) product derivative. Hence the exact fixed-radius optimizer and centered feasibility in \cite[Lemma~5.1]{tie} extend uniformly to \([1,r]\), including across the orientation tie. The diagonal comparison and localization use the generators of \(K_g\) directly.

In particular \(V_d,W_d\) are the same scalar values as at \(g=1\), because their formulas depend only on \(v,z,\Gamma\). To recall the calculation, let \(a_\beta=a_c+G\beta/2,\ b_\beta=b_*+s_0\beta/2,\ d_a=a_\beta-a,\ d_b=b_\beta-b,\ q_*=\max(0,d_a/T^2,Td_b)\). At the relaxed endpoint minimizing radius the cap and gauge residuals move \(Q\) from 1 to \(1+q_*h+O(h^2)\). The product derivative there is \(T^2h^2+O(h^3)\), and the product increment is \(\tau q_*h+O(h^2)\), so this raises the relaxed minimum by \(Tq_*h^3+O(h^4)\). To justify evaluation at the relaxed radius, the added cost is the integral of the product derivative between two uniformly Lipschitz product endpoints. Its Lipschitz constant is \(O(h^2)\). Strong convexity of the relaxed cost then bounds the radius change by \(O(h^2)\) and its cost effect by \(O(h^4)\), even at simultaneous threshold ties. The scalar expansions in \cite[\S6]{tie} give
\[
W_d-V_d=\tfrac14 h^2+
\left[c_0+\frac{6r+1}{8}\beta+\frac{s_0d_a+Gd_b}{8}-Tq_*\right]h^3+O(h^4),
\qquad c_0=(11r+4)/16 .
\]
All scalar remainder estimates are uniform by the source's compact-parameter analyticity and curvature bounds. None of the scalar inputs were changed.

Using the exact \(V_1=W_1=C\) and excluding orientation 0 gives \(V=\min(V_d,C),\ W=\min(W_d,C)\). Define the first-order tie by \(\beta_*(g)=r(2-g)/3\). A positive gap implies \(V_d<C\), hence \(\beta\le \beta_*(g)+O(h)\). The exact gap is
\[
 W-V=\min\{W_d-V_d,(C-V_d)_+\}.
\] The threshold gain satisfies \((s_0d_a+Gd_b)/8\le Tq_*/4\), since \(s_0T^2+G/T=2T\). This proves the upper coefficient \(c(g)\) in construction scale. The zero gap satisfies the upper bound for small \(h\).

For each fixed \(g<r\), take fixed \(0<\beta<\beta_*(g)\) sufficiently close to the tie and \(a=a_\beta+\sqrt h,\ b=b_\beta+\sqrt h\). The strict first-order comparisons make both minima diagonal. Then \(q_*=0\) and the threshold gain is \(O(\sqrt h)\). The true cubic coefficient is \(c_0+(6r+1)\beta/8\), since \(\delta=h\). Let \(\beta\uparrow\beta_*(g)\) after \(h\downarrow0\) to recover the sharp coefficient within the enlarged family. The whole first-order interval \(1\le g<r\) therefore gives a decreasing ceiling. The largest value occurs at \(g=1\).

\section{Endpoint metric through second order}

This calculation covers sequences \(g\to r\) with \((r-g)/h\to\ell\in[0,\infty)\) and \(a,b,\beta\) converging to limits, denoted \(a_0,b_0,\beta_0\). The case \((r-g)/h\to\infty\) has the exact metric because the positive first-order slack dominates the bounded second-order term.

Set
\[
D_* = G+GT\beta_0-\tau a_0-T\ell.
\]
Expansion of \(E_w\), using \(d=Gh+(-a-GT\beta)h^2+O(h^3)\), gives \(E_{w,x}-E_{w,y}=1+h+D_*h^2+o(h^2)\). In particular for \(g=r\) and the original cap and gauge threshold path the second-order strip deficit is positive. The other potentially tight strips are still strict or exact as in \S2. The exact metric expansion along such a sequence is
\[
\delta=h+\frac{\max(0,D_*)}{2}h^2+o(h^2).
\]

To prove it, first \(M\) is feasible at excess \(h+O(h^2)\). This and the exact six-contact lower bound place \(\delta\) in \([h,h+O(h^2)]\). Optimal maps exist by compactness from common inner and outer ball bounds. For an optimal map, compose with a fixed symmetry after extracting a subsequence, to write its relative map as \(I+\Delta\to I\). The displacement is \(O(h^2)\): if \(\|\Delta\|/h^2\) were unbounded, divide the six contact inequalities by \(\|\Delta\|\) as in \S2 to obtain the same impossible homogeneous limit. Pass to a limit of \(\Delta/h^2=X\) and \((\delta-h)/h^2=c\). The six earlier contacts and the added outer strip at \(E_w\) require
\[
x\le c,\quad q+t\le c,\quad s_0(x-q)+\tau(t-y)\le c,\quad
q\le Gx,\quad x+y\ge0,\quad t-y\ge0,\quad D_*+x-q\le c .
\]
Thus \(q-x\le Tx\), and \(q-x\le c-(x+t)\le c\) because \(x+t\ge x+y\ge0\). Consequently \(D_*\le2c\), so \(c\ge (D_*)_+/2\). This is attainable in the limiting system: at \(c_0'=(D_*)_+/2\), take \(x=c_0'/T,\ y=t=-x,\ q=x+c_0'\). Every inequality holds. For any \(\epsilon>0\), use \(c=c_0'+\epsilon\) and perturb this matrix by \((\Delta x,\Delta y,\Delta q,\Delta t)=(\epsilon/2,-\epsilon/4,\epsilon/2,0)\). All the inner inequalities then have positive slack, and all the outer inequalities are strict with the larger \(c\). For instance \(q+t\) increases by only \(\epsilon/2\), \(x-q\) is unchanged, and \(t-y\) increases by \(\epsilon/4\). This strict point gives the finite sandwich for \((I+h^2X)M\) for all sufficiently small \(h\) along the sequence, by the following side checks.

\begin{itemize}
\item At \(e_1\), the other limiting tight sides are \([E,C_v]\), \([-E_2,-J_z]\) and \([E_w,-J_z]\). The first has slack \(h/(1+h-d)\). The reflected side \([-E_2,-J_z]\) has normalized supporting form \((1-h/\sigma,-1)\), so its slack at \(e_1\) is exactly \(h/\sigma=h/s_0+O(h^2)>0\). This survives the \(O(h^2)\) map perturbation. The side \([E_w,-J_z]\) has limiting normalized row \((1,-1)\), and its deficit at \(e_1\) is the row applied to \(E_w-e_1=(1-g)h(1,G)+O(h^2)\). Its leading coefficient at \(g=r\) is \((r-1)T=1\).
\item The line through \(C_v,E_2\) has height \(1+h+O(h^3)\) at \(x=1\), since \(C_{v,x}=1+O(h^2)\) and the slope is \(O(h)\). At \(x=0\) its height is \(1+\beta h+O(h^2)\). Thus the other limiting tight side at \((1,1)\) has first-order slack \(h\), and this same side at \(e_2\) has first-order slack \(\beta h\). Both signs are strict.
\item The remaining limiting tight side at \(e_2\) is \([J_z,Mw_g]\). Apply its pullback \(n_\ell\) at \(M^{-1}e_2\), where \(n_u=1\). Its deficit is \(k_h(z_y,s)\cdot M^{-1}e_2\), with a strictly positive order-\(h\) coefficient because \(s\to s_0>0\) and \(k_h/h\) is bounded below. Opposite tests follow by symmetry.
\end{itemize}

Every other inner test has strict limiting slack. At the outer vertices all other tests have strict limiting slack or strictly positive order-\(h\) slack: this includes the \(x\)-strip at \(E_w\) and the positive \(x-y\) test at \(E\), whose slacks are \(ghL_*\) and \(d\). The \(O(h^2)\) perturbation preserves all these strict tests. Let \(\epsilon\downarrow0\).

\section{What the endpoint changes and what remains}

Uniformly on the family, the six-contact lower bound gives \(\delta\ge h\). Since \(c(g)>0\), the construction-scale upper bound implies \(W-V\le \delta^2/4+c(g)\delta^3+C_1\delta^4\) with a uniform \(C_1>0\). The upper estimate gives
\[
\limsup\frac{W-V-\delta^2/4}{\delta^3}\le c(r)
\]
for \(g\to r\). The second-order correction, when positive, subtracts \((D_*)_+/4\) from the coefficient. The ceiling \(c(r)\) is approached by paths \(g=r-\ell h\) with \(\ell\) fixed large enough that the strip retains positive order-\(h^2\) slack on the chosen threshold paths. Use fixed \(\beta<\beta_*(r)\) first, then take \(\beta\uparrow\beta_*(r)\).

For \(g=r\) exactly, let \(D_{\rm cap}=G+GT\beta-\tau a_\beta=(1+3r)/4+(4+5r/2)\beta>0\). The optimal intrinsic coefficient at each fixed \(0<\beta<\beta_*(r)\) is attained asymptotically by raising \(a\) from \(a_\beta\) to \(a_\beta+D_{\rm cap}/\tau=4+3r+(10+7r)\beta\) and keeping \(b\) at its gauge threshold. Indeed when \(a<a_\beta\), the threshold terms in \S4 cannot increase the coefficient and the metric penalty is at least \(D_{\rm cap}/4\). When \(a\ge a_\beta\), choosing \(b=b_\beta\) maximizes the threshold terms at that \(a\) because \(G/(8T)<T\). With \(u=a-a_\beta\ge0\), the total loss is \(s_0u/8+(D_{\rm cap}-\tau u)_+/4\). It decreases up to \(u=D_{\rm cap}/\tau\), then increases. The optimized coefficient simplifies to \((21r+2)/32+(r-2)\beta/4\). Adding \(\sqrt h\) to both chosen parameters gives positive outer strip slack \(\tau h^{5/2}+O(h^3)\). Thus \(M\) is feasible at factor \(1+h\), and the six-contact argument gives \(\delta=h\). The cap and gauge margins give diagonal endpoint attainment for every fixed \(\beta\) in this open range. The upper bound at a limiting tie follows from the same \(\beta\le\beta_*(r)+O(h)\) argument. These statements refer to the displayed bounded family when its parameter ranges include the stated optimizing paths.

Any sequence in the prescribed boxes with \(1\le g\le r\) has subsequences with \(g\to g_\infty\). The upper comparison in intrinsic scale bounds its limsup by \(c(g_\infty)\). The benchmark is therefore sharp in this particular enlarged contact-shift family.

\section{Scope, further extensions, and assurance}
\paragraph{Scope and further directions.}
The cubic bound covers the displayed family on bounded parameter boxes and
compact interior \(\beta\)-intervals. The exact endpoint has a separate
optimized coefficient at fixed \(\beta\). The sharp cubic coefficient for
general symmetric decagons and an effective common cutoff remain open.

\paragraph{Research standard, status and verification.}
The author uses his own published \emph{AI Assisted Mathematical Research
Public Release Standard}, version 2.6, editorial edition 2, and its
organization and readability companion \cite{aimr,guide}. The metric and
index claims are provisional. The support report maps their arguments,
dependencies and exact checks. The finite replay tests selected formulas
and feasible enclosures. The written argument supplies the continuous
comparisons and the uniformity estimates.

\paragraph{AI assistance and actual human assessment.}
Robert Barritz directed the investigation and retains responsibility for
the work. Codex developed the proof, exact checker and manuscript. ChatGPT
provided adversarial component review of the RP1 proof note and identified
the missing reflected endpoint side test and stale replay instructions.
Claude (Anthropic) provided adversarial manuscript review of Revision~1.
The report records each review's actual context and scope. The extent of the
author's technical examination is undocumented. Qualified human examination
and formal proof verification are undocumented.

\paragraph{Tools and supporting material.}
The support ZIP contains the exact finite checks, replay instructions and
the Verification and Reproducibility Report at
\path{report/PLANAR_DECAGON_LONGER_SPLIT_VERIFICATION_REPORT_V1_20261113.pdf}.

\paragraph{Reuse and corrections.}
The intended license for original release material is CC0 1.0. Third-party
material retains its own terms. Report corrections with the edition and
affected statement at \url{https://tally.so/r/XxVr7O}.

\Needspace{9\baselineskip}

\end{document}